\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,array,microtype}
\usepackage[margin=26mm,top=24mm,bottom=26mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{17556C}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfusetitle]{hyperref}
\title{Rational and Radical Realizations of Analytic Orbits\texorpdfstring{\\}{ }via Towers of Normal Closures}
\author{Etsuo Kato}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We ask when a finite autonomous system with algebraic initial data can reproduce a convergent analytic orbit using specified radical operations. Over a stabilized observation field we form successive normal closures. Each new Galois kernel embeds in a direct power of its predecessor, yielding criteria for real square roots and complex radicals of prescribed prime degrees. For general real radicals we choose a stabilized field containing the first two observations. Realization is then equivalent to the existence of a finite extension in real Puiseux germs whose shift by one period of a recurrent side lies in a real radical tower over that extension. Two cubic examples have identical actions on the observation tree but differ in real radical realizability. We separate six operation classes and interpret normalized growth of the normal closures as a tree-group dimension. At limit degree two, a superattracting square-root system attains half the maximal growth rate.
\end{abstract}

\section{Observations and allowed operations}

Let $T$ be a nonconstant real analytic germ at a fixed point $\alpha$. Assume $x_n\to\alpha$, $x_n\ne\alpha$, $x_{n+1}=T(x_n)$ eventually, and a tail lies in $\mathbb A=\mathbb R\cap\overline{\mathbb Q}$. The algebraicity assumption concerns only the tail. The limit $\alpha$ may be transcendental. A realization consists of a finite vector of real algebraic initial data, a fixed update $R$, and a fixed observation $h$ with
\[
s_{j+1}=R(s_j),\qquad h(s_j)=x_{n_0+j}\qquad(j\ge0).
\]

Both maps use the designated operations with finitely many algebraic constants. They must be defined along the realized orbit. No procedure for extracting the initial state from $x_0$ is required.

We consider polynomials, rational functions, real square roots with field operations, general real radicals, complex radicals, and semialgebraic maps over $\mathbb A$. Real even roots are nonnegative and odd roots are real. Complex operations use pairs of real components and fixed principal roots, with algebraic rotations allowed. We use arguments in $(-\pi,\pi]$ and assign zero to the root of zero. Complex conjugation and extraction of real and imaginary parts are permitted. In a complex radical formula every conjugate intermediate can be adjoined in parallel by the same root degrees. Write $\Pi$ for the permitted set of prime root degrees. Composite root degrees can be factored into successive prime degrees, with the same principal value. The empty set recovers rational operations. All formulas have fixed finite length. In particular root choices cannot encode an external sequence.

Set $X_j=T^{\circ j}(x)$, $K_n=\mathbb A(X_0,\ldots,X_n)$ and $K_\infty=\bigcup_n K_n$ in the meromorphic germ field. Write $m=\operatorname{trdeg}_{\mathbb A}K_\infty$. Every listed operation is semialgebraic. For a $D$-dimensional system, the image of the map to $D+1$ successive outputs has dimension at most $D$, giving a nonzero polynomial relation. It holds as an analytic identity because the tail accumulates at $\alpha$. Composition $\sigma(f)=f\circ T$ is injective, so a first dependence propagates to all later iterates. Hence $m\le D$. The companion paper \cite[Theorem~2.1]{ref1} proves that $m$ coordinates suffice for a semialgebraic realization when $m<\infty$ and the tail is algebraic. We use its rational realization criterion \cite[Proposition~7.1]{ref1} in Section~2. Local Nash realization theory \cite{ref2} also relates dimension to observations, in a continuous-time input–output setting. Here we prescribe one discrete orbit and allow an arbitrary finite transient. A superscript $+$ denotes the next state. The order of a scalar law is the vanishing order of $T(x)-\alpha$ at $\alpha$.

We distinguish the ordinary limit degree of difference fields \cite{ref3} from the degrees of normal closures. The former tracks a single sequence of roots. The latter keep track of all conjugate sequences over one fixed base. This distinction arises because a finite state can retain information lost under observation.

\section{Rational realization}

For finite $m$, let $d$ be the eventual value of $[K_{n+1}:K_n]$. Once finite these degrees are nonincreasing since $K_{n+2}=K_{n+1}\sigma(K_{n+1})$ and $\sigma(K_n)\subset K_{n+1}$.

\noindent \textbf{Lemma~2.1 (specialization along a subsequence).} Given a realization, the current state and all future intermediate quantities may be represented in a common field in which the observation subfield is isomorphic to $K_\infty$. For real operations the field can be ordered compatibly with the signs on a subsequence.

\noindent \textbf{Proof.} Regard each quantity as a sequence indexed by the starting time. Include every fixed finite forward shift. For complex computations take real and imaginary parts first. Enumerate all polynomials over the countable field $\mathbb A$ in these countably many quantities. Successively pass to infinite subsets with constant sign for each polynomial and take an increasing diagonal subsequence. Modulo eventual equality there, each polynomial expression is either eventually zero or eventually of fixed nonzero sign. The quotient ring is an ordered domain. Pass to its fraction field and adjoin $i$ when needed. The equations for operations persist, including nonvanishing denominators. A polynomial in shifted outputs vanishes eventually on the subsequence exactly when its analytic germ is zero, by the identity theorem. This identifies the observation field. No invariance of the subsequence under time shift is required.~$\square$

\noindent \textbf{Theorem~2.2 (specialization of \cite[Proposition~7.1]{ref1}).} The following are equivalent.

\begin{enumerate}
\item A rational realization exists.
\item $K_\infty$ is finitely generated over $\mathbb A$.
\item $K_{N+1}=K_N$ for some $N$.
\item $m<\infty$ and $d=1$.
\end{enumerate}

\noindent \textbf{Proof.} The rational realization criterion \cite[Proposition~7.1]{ref1} over $\mathbb A$ gives the equivalence of 1 and 2. The algebraic tail supplies the initial data for its rational recurrence. Under 2 a finite set of generators lies in some $K_N$, giving 3. Conversely, if $K_{N+1}=K_N$, shifting the relation $X_{N+1}\in K_N$ repeatedly gives $K_\infty=K_N$. Hence $m<\infty$ and all subsequent degrees equal one, proving 4. Under 4 the degrees eventually equal one, giving 3 and thus finite generation.~$\square$

For the relation to rational recursive sequences \cite{ref4}, see \cite[Section~7]{ref1}. For a rational-valued sequence, a scalar rational recurrence of length $\ell$ starting at index $a$ gives one of length $a+\ell$ starting at index zero by ignoring the first $a$ entries of each observation window. The question here is how to realize further algebraic extensions by restricted operations. Lemma~2.1 also tracks the intermediate quantities in these operations.

\section{A fixed base and propagation of groups}

Assume $m<\infty$ throughout. Theorem~2.2 settles rational realization when $d=1$. Our main interest from here on is $d\ge2$, although the tower construction and the radical criteria also apply when $d=1$.

Choose $r$ with $[K_{j+1}:K_j]=d$ for $j\ge r$. Put $F=K_r$. Then $K_\infty/F$ is algebraic. In a common algebraic closure $\Omega$ of $F$ containing $K_\infty$, write $\operatorname{Nor}_F$ for normal closure over $F$ and set
\[
E_n=K_{r+n},\qquad L_n=\operatorname{Nor}_F(E_n),
\]
\[
\Gamma_n=\operatorname{Gal}(L_n/F),\qquad
G_n=\operatorname{Gal}(L_{n+1}/L_n),\qquad a_n=|G_n|.
\]

We extend $\sigma$ to a field embedding $\Omega\to\Omega$ without assuming surjectivity. Here $L_0=F$. Each restriction $\Gamma_{n+1}\to\Gamma_n$ is onto with kernel $G_n$.

\noindent \textbf{Proposition~3.1.} For every $n\ge0$ we have $\sigma(L_n)\subset L_{n+1}$ for any extension of the shift to the algebraic closure, and
\[
G_{n+1}\hookrightarrow G_n^d.
\]

\noindent \textbf{Proof.} We have $E_{n+1}=E_1\sigma(E_n)$ and $[E_{n+1}:E_1]=d^n=[\sigma(E_n):\sigma(F)]$. Thus the minimal polynomial of a shifted primitive element remains irreducible over $E_1$. Its splitting field there is $E_1\sigma(L_n)$, contained in $L_{n+1}$. Extend the $d$ embeddings of $E_1/F$ to automorphisms $\tau_i$ of the ambient algebraic closure. Taking the compositum over these embeddings gives
\[
L_{n+1}=L_1\prod_{i=1}^d\tau_i\sigma(L_n).
\]

The product denotes a compositum. For any $F$-embedding $\rho$ of $E_{n+1}$ choose $\tau_i$ agreeing on $E_1$. Then $\tau_i^{-1}\rho$ fixes $E_1$ and has image in $E_1\sigma(L_n)$ by normality. This gives one inclusion. The reverse follows from normality of $L_{n+1}/F$. At the next level each factor $\tau_i\sigma(L_{n+1})$ is Galois over $\tau_i\sigma(L_n)$ with group isomorphic to $G_n$. Restriction from $G_{n+1}$ therefore defines the claimed injection, since all factors together generate the field over $L_{n+1}$.~$\square$

In particular $a_{n+1}\mid a_n^d$. Any class closed under subgroups and finite direct products persists once reached. The sets of primes dividing $a_n$ decrease to an eventual set $\mathcal P_\infty$. In fact
\[
\operatorname{supp}(d)\subseteq\mathcal P_\infty\subseteq\operatorname{supp}(d!).
\]

Here $\operatorname{supp}$ denotes the set of prime divisors. The upper bound follows from $G_0\le S_d$. For the lower bound $d^n$ divides $[L_n:F]$, so each prime of $d$ occurs infinitely often.

\noindent \textbf{Theorem~3.2.} Let $\mathcal C$ contain the trivial group and be closed under subgroups, quotients, finite products and extensions. Define
\[
b_{\mathcal C}(\Gamma)=\min\{[\Gamma:H]\mid H\triangleleft\Gamma,\ H\in\mathcal C\}.
\]

Then some $G_N$ belongs to $\mathcal C$ if and only if all sufficiently late ones do. Both conditions are equivalent to the assertion that $b_{\mathcal C}(\Gamma_n)$ is bounded.

\noindent \textbf{Proof.} Proposition~3.1 gives persistence. After entry, $\operatorname{Gal}(L_n/L_N)$ is an iterated extension of groups in the class with index $[L_N:F]$. Conversely choose a minimizing $H$ at stage $n+1$ and let $J$ be its image at stage $n$. Then
\[
[\Gamma_{n+1}:H]=[\Gamma_n:J]\,[G_n:G_n\cap H].
\]

The first factor is at least $b_{\mathcal C}(\Gamma_n)$. A bounded sequence of minima thus stabilizes, forcing the second factor to be one.~$\square$

Babbitt decomposition \cite{ref5} concerns Galois extensions of difference fields (see also \cite{ref6}). Here the base need not be stable under $\sigma$. Indeed $F\sigma(F)=E_1$, so stability would force $d=1$. Proposition~3.1 uses all $d$ conjugate copies of the shifted tower over the fixed base.

\section{Radical criteria}

\noindent \textbf{Theorem~4.1.} Under the preceding assumptions each row gives equivalent conditions.

\begin{center}\small\renewcommand{\arraystretch}{1.18}\begin{tabular}{@{}lll@{}}
\toprule
Allowed operations & Property of some $G_N$ & Equivalent cumulative condition \\
\midrule
Real square roots & a 2-group & odd part of $[L_n:F]$ bounded \\
Complex radicals & solvable & $[\Gamma_n:\operatorname{Rad}(\Gamma_n)]$ bounded \\
Complex prime roots in $\Pi$ & a solvable $\Pi$-group & $b_{\mathcal C}(\Gamma_n)$ bounded for that class \\
\bottomrule\end{tabular}\end{center}

Here $\operatorname{Rad}$ denotes the largest solvable normal subgroup. A $\Pi$-group has no prime divisor outside $\Pi$. Existence of a successful finite stage does not supply a terminating test for failure. We assume no algorithm for computing $m,d$ or $r$.

\noindent \textbf{Lemma~4.2 (conjugate towers).} For a realization in any row of Theorem~4.1, let $\mathcal C$ be the corresponding group class. There is a constant $c$ such that each $\Gamma_n$ has a normal subgroup in $\mathcal C$ of index at most $c$.

\noindent \textbf{Proof.} In Lemma~2.1 let $B$ be generated over $F$ by the current state, adjoining $i$ in the complex case. Choose a transcendence basis $z$ for $B/F$ and let $B^*$ be the finite normal closure of $B/F(z)$. For each $n$, the finitely many calculations producing $E_n$ use a tower of allowed radicals over $B$. With complex constants all roots of unity are already present since $\mathbb A(i)=\overline{\mathbb Q}$.

Over $B^*$ take all conjugate calculations under embeddings fixing $F(z)$. Start with $B^*$ and at each step adjoin every conjugate of the next radical, including conjugates of intermediate complex values. The resulting fields are normal over $F(z)$ by construction. At each step the group over the preceding field embeds into a product of cyclic groups of the corresponding prime order, or of order two for square roots. Vanishing radicands contribute nothing. The group over $B^*$ belongs to the indicated class by extension closure.

Since $z$ remains algebraically independent over the algebraic extension $\Omega/F$ (taken in a common overfield), all $F$-conjugates of $E_n$ occur in this construction. It follows that $\operatorname{Gal}(B^*L_n/B^*)$ belongs to the class. By restriction its image is normal in $\Gamma_n\simeq\operatorname{Gal}(L_n(z)/F(z))$ because $B^*/F(z)$ is normal. Its index is at most $[B^*:F(z)]$, independent of $n$. This gives the required uniform bound.~$\square$

\noindent \textbf{Lemma~4.3 (transport between sides).} On the eventual cycle of sides there are embeddings $\iota_s$ of $\Omega$ extending the given germs on side $s$. For a transition $s\to s'$ let $\widetilde\sigma$ substitute the next positive local parameter. Then for every $N\ge0$,
\[
\widetilde\sigma\bigl(\iota_{s'}(L_N)\bigr)\subseteq\iota_s(L_{N+1}).
\]

\noindent \textbf{Proof.} On each side visited infinitely often, use the positive local parameter $u=|x-\alpha|$ and embed the algebraic closure of $F$ into convergent complex Puiseux germs in $u$ by extending the given embedding of $K_\infty$ (Newton–Puiseux theory \cite{ref7}). A nonconstant analytic germ maps each sufficiently small side into a definite side. After discarding a transient the sides form a cycle of length one or two. Choose an embedding for each visited side. Substitution of the next positive parameter into the target-side representatives defines a shift embedding into the source-side Puiseux field. Its images are algebraic over $F$ since $\sigma F\subset E_1$. Thus, in the source copy of the algebraic closure, Proposition~3.1 applies to this embedding. Indeed $\iota_s(\Omega)$ is algebraically closed, so $\iota_s^{-1}\widetilde\sigma\iota_{s'}$ is defined on $\Omega$ and extends $\sigma$ on $K_\infty$.~$\square$

\noindent \textbf{Lemma~4.4 (evaluation).} A fixed finite list of radical expressions in algebraic Puiseux germs over $F$, with prescribed germ branches and nonzero germ denominators, can be evaluated from the input germs by fixed allowed operations on a sufficiently short side. In the quadratic case real square roots on pairs of components suffice. At sufficiently late orbit points the values are algebraic.

\noindent \textbf{Proof.} Every nonzero denominator and each nonzero real or imaginary component has eventual fixed sign by its leading Puiseux term. Thus a radicand eventually stays on the cut or avoids it, and a nonzero radicand never vanishes there. For a nonzero radicand, by continuity on that interval a selected complex root differs from the principal one by a constant root of unity on a sufficiently short side, including the case of a radicand on the cut. A zero radicand gives zero. For square roots use the real components $\pm\sqrt{(|w|+\Re w)/2}$ and $\pm\sqrt{(|w|-\Re w)/2}$ with signs fixed by the chosen branch, where $|w|=\sqrt{(\Re w)^2+(\Im w)^2}$. Identically zero components are handled separately.

For real radical towers a nonzero real radicand has constant sign on a short side. An even radical then requires a positive radicand and differs from its nonnegative root by a fixed sign. Odd real roots are unique. The zero case again gives zero.

At a sufficiently late algebraic starting value all generators evaluate to algebraic numbers. Indeed their polynomial equations over $F$ have algebraic evaluated coefficients and nonvanishing leading coefficients there. Conjugation fixes $F$, so conjugates and hence real and imaginary components are algebraic over $F$ as well. The operations preserve algebraicity.~$\square$

\noindent \textbf{Proof of Theorem~4.1.}

\noindent \textbf{Necessity.} This follows from Lemma~4.2 and Theorem~3.2.

\noindent \textbf{Sufficiency.} Choose generators of $L_N$ over $\mathbb A$ including $X_0$. By Proposition~3.1 their shifts lie in $L_{N+1}$. A 2-group admits a series with successive factors of order two. A solvable $\Pi$-group admits a series with cyclic factors of prime orders in $\Pi$. After adjoining $i$ in the complex radical case the group can only shrink. Cyclic prime extensions with the corresponding roots of unity are generated by a prime radical. Indeed a generator of the cyclic group acts diagonally on the extension as a vector space, and a nonfixed eigenvector has its prime power in the base. Thus the finitely many shifted generators have fixed radical expressions.

For each transition use Lemma~4.3 to express the target generators after substitution in the source field at level $N+1$. Choose the radical expressions separately on each side. Lemma~4.4 supplies algebraic initial vectors and fixed formulas valid on the whole remaining tail. Store each complex generator as its two real components. For a single side this already gives the update with observation $X_0$. For a cycle of length two, store both consecutive generator vectors, update each by its own two-transition composition, and emit the two observations in order. This can be implemented by a bit $b$ toggled by $1-b$, holding the vectors for the first tick and replacing them on the second via $(1-b)v+bR^2(v)$ with the corresponding fixed composition for each vector. Both compositions are defined on their own vectors on every tick. This avoids evaluating an expression on the wrong side.

Finally $[L_n:F]=\prod_{j<n}a_j$, so bounded odd part is equivalent to eventual 2-groups and hence, by Theorem~3.2, to bounded $b_{\mathcal C}$ for the class of 2-groups. The other cumulative statements follow from Theorem~3.2.~$\square$

When complex radical realization is possible, $\mathcal P_\infty$ is the least permissible prime set. For $d=2$ square roots always suffice. The next example shows why the base in the theorem must be kept fixed.

\section{A persistent symmetry in individual normal closures}

\noindent \textbf{Proposition~5.1.} A real square-root realization can have a non-2-group as the normal-closure group of every individual extension $K_{n+1}/K_n$.

\noindent \textbf{Proof.} Take $u_0=1/2$, $u^+=u^2$ and $\zeta$ a primitive cube root of unity. With the square roots equal to one at zero observe
\[
x=3-\sum_{j=0}^2\sqrt{1-\zeta^ju/2}.
\]

The two nonreal terms sum to $\sqrt{2(1+u/4+\sqrt{1+u/2+u^2/4})}$. The sum of all three is invariant under $u\mapsto\zeta u$. Hence $x=X(u^3)$ with $X(t)=3t/128+O(t^2)$, so $X'(0)=3/128\ne0$. Conjugating squaring by $X$ gives the scalar analytic law on a tail. No inverse near the initial value is needed.

Work over $\overline{\mathbb Q}(u)$ and put $z_{k,j}^2=1-\zeta^ju^{2^k}/2$. The zeros are simple and pairwise disjoint (their radii are $2^{1/2^k}$, with distinct arguments across $j$ at each level). Their valuations give independent square classes. Let $M_n$ be generated by $u$ and all these radicals through level $n$ over $\overline{\mathbb Q}$. The order-three action $u\mapsto\zeta u$, $z_{k,j}\mapsto z_{k,j+2^k}$ (indices modulo three) fixes all observations. Let $D_n$ be its fixed field in $M_n$. Then $K_n\subset D_n$ and $M_{n+1}/D_n$ has group $(C_2)^3\rtimes C_3$. The eight signed sums at the next level are distinct, and differences recover each new radical. Their squares recover $u^{2^{n+1}}$, which together with $u^3\in D_n$ recovers $u$. As $M_n=D_n(u)$, the splitting field of the new observation over $D_n$ is $M_{n+1}$. Base extension can only shrink a splitting group, so the original group cannot be a 2-group.~$\square$

Proposition~5.1 and Theorem~4.1 use different base fields. Proposition~5.1 takes a new normal closure over $K_n$ at each step. With a fixed stabilized base $F=K_r$, the square-root realization instead forces the odd part of $[L_n:F]$ to stabilize. In particular, any contribution from the prime three to these degrees is confined to finitely many initial kernels.

\section{Strict separation of operation classes}

Write $\mathrm{Poly},\mathrm{Rat},\mathrm{Sqrt},\mathrm{RealRad},\mathrm{ComplexRad},\mathrm{Semi}$ for the six classes of realizable tails in the order listed in Section~1. Here $\mathrm{ComplexRad}$ permits every prime degree.

\noindent \textbf{Theorem~6.1.} For the orbits of Section~1 the following inclusions are strict.
\[
\mathrm{Poly}\subsetneq\mathrm{Rat}\subsetneq\mathrm{Sqrt}
\subsetneq\mathrm{RealRad}\subsetneq\mathrm{ComplexRad}
\subsetneq\mathrm{Semi}.
\]

The inclusions follow by simulation. For odd $k>1$ take $w$ the principal complex $k$th root of real $x$. The real linear form $\Re w-\cot(\pi/(2k))\Im w$ gives the real root on both rays, including zero. The coefficient is algebraic.

\subsection{Three arithmetic obstructions}

Take $t_0=1/2$, $t^+=t^2$. Each of $t,\ t/(1+t),\ \sqrt{1+t}-1,\ \sqrt[3]{1+t}-1$ is locally invertible at zero and gives a scalar analytic iteration of order two. Each uses just one state with the operations in its formula. Write $\Phi_n=2^{2^n}+1$. The integers $\Phi_n$ are pairwise coprime by $\prod_{j<n}\Phi_j=\Phi_n-2$.

A polynomial realization stays in a number ring with finitely many rational primes inverted, by clearing denominators in the constants and initial state. Its rational outputs cannot include $1/\Phi_n$ for all late $n$. A rational realization stays in one number field. For $n\ge1$, $\Phi_n$ lies strictly between successive squares. Pairwise coprimality makes the square classes independent, so a fixed number field cannot contain all $\sqrt{\Phi_n}$.

For cube roots, each $\Phi_n$ has an odd prime factor of valuation not divisible by three. Otherwise $\Phi_n=b^3$ and $(b-1)(b^2+b+1)=2^{2^n}$ with the second factor odd and greater than one. The numbers $1+t_n$ have the same odd valuations as $\Phi_n$. Over $\mathbb Q(\zeta_3)$ the normalized valuations double over three and are unchanged elsewhere. Each fresh prime is unramified in the earlier cubic radical steps when it is different from three, because all previous radicands are units there. Discard the one possible index involving three. Hence arbitrarily long lists of these cube roots generate degrees divisible by arbitrarily high powers of three, by the valuation of a fresh radicand. A finite initial number field followed by quadratic extensions cannot contain them. This proves the first three strict inclusions.

\noindent \textbf{Proposition~6.2.} These three separations persist at a common transcendental limit with minimum semialgebraic dimension two and identical jets to any given finite order.

\noindent \textbf{Proof.} Add a state $s_0=0$, $s^+=s+t$. Choose $q=2^k$ large, $u=t^q$, and output $s+(1-2t)g(u)$ for
\[
g(u)=0,\quad u/(1+u),\quad\sqrt{1+u}-1,\quad\sqrt[3]{1+u}-1.
\]

The initial output is zero. Write $\varphi(t)=\sum_{j\ge0}t^{2^j}$. The common limit $\alpha=\varphi(1/2)$ is the transcendental Kempner number \cite{ref8}. Since $\alpha-s_n=\varphi(t_n)$, the output equals $X_g(t_n)$ where
\[
X_g(t)=\alpha-\varphi(t)+(1-2t)g(t^q).
\]

For $q\ge2$ we have $X_g'(0)=-1$. Thus $T_g=X_g\circ(t\mapsto t^2)\circ X_g^{-1}$ has order two. The $X_g$ agree modulo $t^q$, so their local inverses agree modulo $(x-\alpha)^q$ by inversion of truncated series. Composition gives identical jets through order $q-1$.

A zero-dimensional autonomous system has constant output. If a one-dimensional system existed, Section~1 would give an irreducible $P\in\mathbb A[x,y]$ with $P(x,T_g(x))=0$. Then $P(\alpha,\alpha)=0$, forcing $P(x,x)\equiv0$ by transcendence. Irreducibility makes $P$ a multiple of $y-x$, contradicting order two. The two displayed states attain the lower bound.

For the rational correction the denominator $\Phi_{n+k}$ can cancel against $1-2t_n$ only at odd primes dividing $2^q+1$. Indeed $2^{2^n}\equiv2$ at any such common prime. Pairwise coprimality therefore rules out cancellation for all sufficiently large $n$. The $s_n$ have only powers of two in their denominators, so the polynomial obstruction persists. In the radical cases subtraction of $s_n$ and division by $1-2t_n$ recover the same radicals as before over the rational numbers for $n\ge1$.~$\square$

\subsection{Fresh symmetric groups}

Consider the local inverse $Q$ of one of the polynomials below, with $x=Q(t)$ and $t^+=t^2$ starting at a sufficiently small positive rational. Then $T(x)=Q(P(x)^2)$ is analytic of order two and a root of fixed real rank gives a semialgebraic observation. The indicated derivative ensures local invertibility. For small positive $t$ select the middle real root in the cubic and the largest real root in the other two cases.

\begin{center}\small\renewcommand{\arraystretch}{1.18}\begin{tabular}{@{}lrrrr@{}}
\toprule
$P(y)$ & $Q(0)$ & $P'(Q(0))$ & degree $e$ & critical radius \\
\midrule
$y^3-3y$ & 0 & $-3$ & 3 & $2$ \\
$y^5-y$ & 1 & $4$ & 5 & $4/5^{5/4}$ \\
$y^4-y$ & 1 & $3$ & 4 & $3/4^{4/3}$ \\
\bottomrule\end{tabular}\end{center}

\noindent \textbf{Lemma~6.3.} Over $\mathbb C(t)$ the splitting fields of $P(y)-t^{2^j}$ have group $S_e$ and are linearly disjoint as a family.

\noindent \textbf{Proof.} The original connected polynomial cover has simple finite critical points with distinct values of common absolute value $\rho$ given in the table, as follows by evaluating $P$ at the zeros of its derivative. A loop about each finite critical value acts as a transposition by the local quadratic expansion. Such loops generate the fundamental group of the punctured plane. Transitivity implies that the graph of these transpositions is connected, hence the group is $S_e$. The cyclic power cover ramifies only at zero and infinity. Its intersection with the original splitting field is Galois and kills the finite inertia transpositions, hence is trivial. The pullback therefore retains $S_e$ and the simple finite inertia away from zero. At level $j$ the nonzero finite branch radii are the $2^j$th roots of the original radius, distinct across levels since $\rho\ne1$. The intersection with the compositum of earlier splitting fields again kills all these transpositions. Their normal closure is $S_e$, proving disjointness by induction.~$\square$

The next lemma is the ordered-field form of the classical casus irreducibilis. Compare \cite[Theorem C]{ref9}, which gives uniqueness of the real root for irreducible odd-degree polynomials over real number subfields when a root belongs to a real repeated radical extension. We give the argument because the field from Lemma~2.1 may be non-Archimedean.

\noindent \textbf{Lemma~6.4.} Over an ordered field $k_0$, an irreducible cubic with three distinct roots in a real closure cannot acquire a root in a tower of real radicals in that closure.

\noindent \textbf{Proof.} Refine each radical into prime steps. For a nonzero real $\beta$ with $\beta^p\in k_0$, $p$ prime, a degree $b<p$ would give $N(\beta)^p=(\beta^p)^b$. Coprimality then makes $\beta^p$ a $p$th power in $k_0$, hence $\beta\in k_0$ by reality. Thus each nontrivial step has prime degree. At the first step where the cubic becomes reducible it acquires a root. The step must have degree three and be generated by that root. Such a field admits three embeddings into the real closure over the preceding field, whereas a pure cubic step has exactly one.~$\square$

\noindent \textbf{Proposition~6.5.} In each row of the table in Section~6.2, $d=e$ and $G_n=S_e$ for every $n$ with $r=0$. The cubic belongs to $\mathrm{ComplexRad}\setminus\mathrm{RealRad}$, the quintic to $\mathrm{Semi}\setminus\mathrm{ComplexRad}$, and the quartic to $\mathrm{RealRad}\setminus\mathrm{Sqrt}$.

\noindent \textbf{Proof.} Since $t=P(X_0)$ belongs to $K_0$, the degree at each new step is $e$ even after adjoining all earlier splitting fields and complex constants. It is at most $e$ before extension, so $d=e$. With $F=K_0$, the group $G_n$ acts on the new roots and contains the full symmetric action after extension to the previous complex splitting fields. It is thus $S_e$. The quintic excludes complex radicals by Theorem~4.1. The cubic admits them. The quartic group has order 24, so Theorem~4.1 excludes square roots.

\noindent \textbf{Quartic case.} For $s=t>0$ set
\[
\Delta=\sqrt{\tfrac14+(4s/3)^3},\quad
z=\sqrt[3]{\tfrac12+\Delta}+\sqrt[3]{\tfrac12-\Delta},\quad a=\sqrt z.
\]

The two cube roots have product $-4s/3$, so $z^3+4sz=1$. Strict monotonicity gives $0<z<1$. Now
\[
y^4-y-s=
\left(y^2-ay+\tfrac12(z-1/a)\right)
\left(y^2+ay+\tfrac12(z+1/a)\right).
\]

The second factor has negative discriminant. The larger root of the first is $(a+\sqrt{2/a-z})/2$, which tends to one as $s\downarrow0$. This gives the selected observation using real square and cube roots with the single state $t$.

\noindent \textbf{Cubic case.} Suppose a real radical realization exists. Use the ordered field of Lemma~2.1 with $B=K_0(\text{current state})$ and transcendence basis $\mathbf w$ over $K_0$. The positive integers $[BK_n:K_n(\mathbf w)]$ are finite and nonincreasing by base extension. Once constant they give $[BK_{n+1}:BK_n]=3$. The cubic for the next observation is therefore irreducible over $BK_n$. Its discriminant $27(4-t^{2^{n+2}})$ is positive in the subsequence order, so it has three distinct real roots. Adjoining the finitely many real operations computing the next observation from the current state over $BK_n$ contradicts Lemma~6.4.~$\square$

\noindent \textbf{Proof of Theorem~6.1.} The simulations above give the inclusions. The rational, square-root and cube-root observations of Section~6.1 witness strictness of the first three. The cubic and quintic of Proposition~6.5 witness the remaining two, respectively.~$\square$

\subsection{Comparison at degree four}

The quartic of Proposition~6.5 admits a formula using square and cube roots and excludes every square-root realization. In comparison, $x=(1+t)^{1/4}-1$ with the same squaring update uses two square roots. Here $t=(1+x)^4-1$, and at each step a new simple zero of $1+t^{2^j}$ gives an Eisenstein polynomial of degree four, since earlier fourth roots are unramified there. Hence this example also has $d=4$.

\section{Growth of the normal closures}

For comparison, the entropy of a finitely $\sigma$-generated separable difference-field extension equals the logarithm of its limit degree \cite[Theorem~5.19]{ref10}. Here we measure the growth of the kernels over a stabilized observation field. The normalizing factor reflects the $d^n$ possible paths of length $n$. Write $v_\ell$ for the exponent of a prime $\ell$ in an integer.

\noindent \textbf{Proposition~7.1.} For $d\ge2$ the limit
\[
\eta(T)=\lim_{n\to\infty}d^{-n}\log a_n
=\lim_{n\to\infty}\frac{(d-1)\log[L_n:F]}{d^n-1}
\]
exists in $[0,\log(d!)]$. The limits of $d^{-n}v_\ell(a_n)$ also exist for each prime $\ell$. All these limits and $\mathcal P_\infty$ are independent of the choice of stabilized index $r$.

\noindent \textbf{Proof.} Proposition~3.1 gives a nonincreasing sequence in each case, bounded below by zero. Use $a_0\le d!$ and the weighted average with weights $d^j$ for the second formula.

Increase $r$ by one and denote the new tower by primes. Proposition~3.1 gives $L'_n=E_1\sigma(L_n)$. Restriction to $\sigma(L_{n+1})$ embeds $G'_n$ in $G_n$ up to the shift isomorphism. Conversely, $L_{n+2}$ is generated over $L_{n+1}$ by the $\tau_i(L'_{n+1})$, and each $\tau_i(L'_n)$ lies in $L_{n+1}$. Restriction embeds $G_{n+1}$ in $(G'_n)^d$. Thus
\[
a'_n\mid a_n,\qquad a_{n+1}\mid(a'_n)^d.
\]

For $w=\log$ or $v_\ell$ this gives
\[
d^{-n-1}w(a_{n+1})\le d^{-n}w(a'_n)\le d^{-n}w(a_n).
\]

The outer terms have the same limit. Likewise the prime support of $a'_n$ lies between those of $a_{n+1}$ and $a_n$. Repeating this argument compares any two stabilized indices.~$\square$

In Proposition~6.5 the constant values $a_n=e!$ give $\eta(T)=0$ even for the nonsolvable quintic. Thus zero growth does not imply radical realizability.

For $x=\sqrt{1+t}-1$ and $t^+=t^2$, $F=K_0$ contains $t$. The simple roots of $1+t^{2^j}$ for distinct $j\ge0$ are disjoint. For $j\ge1$ the extension $K_0=\mathbb A(t,\sqrt{1+t})$ over $\mathbb A(t)$ is unramified at these zeros, so the corresponding valuations still have order one. Their valuations give independent square classes, so $a_n=2$ and $\eta(T)=0$.

The next example uses the full automorphism group of a rooted binary tree. In arboreal Galois theory one often studies preimages of a single map \cite{ref11}. Here each vertex has the two successors $1\pm\sqrt{1-5x^2}$ of an algebraic correspondence. The orbit follows the minus branch.

\noindent \textbf{Proposition~7.2.} For $T(x)=1-\sqrt{1-5x^2}$ with $x_0=1/10$ and $r=0$ we have $d=2$ and
\[
a_n=2^{2^n},\qquad [L_n:F]=2^{2^n-1},\qquad \eta(T)=\log 2.
\]

\noindent \textbf{Proof.} Rationalizing the numerator gives $0<T(x)\le5x^2$ for $0<x\le1/10$. The leading term of $T$ at zero is $5x^2/2$. Work first over $\mathbb C(x)$ and form the binary tree of the correspondence $y(2-y)=5x^2$. Define
\[
Z_0=\{\pm1/\sqrt5\},\qquad Z_{j+1}=\{x:5x^2=y(2-y),\ y\in Z_j\}.
\]

All these points lie in the open unit disk, since $|x|^2<3/5$ for $|y|<1$. At most one of $y,2-y$ lies in the disk. Thus the path from a point of $Z_n$ to $Z_0$ in $n$ steps is unique. Fix an extension of the 5-adic valuation normalized by $v(5)=1$. Negative valuation of $y$ implies $v(2-y)=v(y)$, giving $v(x)=v(y)-1/2$. Consequently the levels are disjoint and no path vertex is zero.

Inductively suppose the splitting field through level $n$ has full tree group, starting with the trivial tree. Earlier finite branching is confined to $Z_0,\ldots,Z_{n-1}$ since a new quadratic step branches at finite points only above a zero of its radicand, and all vertices are integral over $\mathbb C[x]$. At $b\in Z_n$ choose a place above $b$. The tree specializes without earlier branching. Exactly one level-$n$ vertex $Y$ reaches $Z_0$ by the unique path. Along it $dy/dx=5x/(1-y)$ is finite and nonzero at each transition. Hence $1-5Y^2$ has valuation one and every other level-$n$ radicand has valuation zero. Transitivity transports this place to isolate each vertex. Parity of valuations proves independence of all $2^n$ square classes.

The next kernel therefore consists of all independent sign changes. This proves the induction and transitivity on paths, identifying the full tree field with the normal closure of a single path. Over $\mathbb A(x)$ the group cannot be smaller than over complex constants or larger than the full tree group. The path degrees and displayed formulas follow.~$\square$

\subsection{Tree dimension and the choice of scales}

Let $\mathcal T$ have the $F$-embeddings of $E_n$ into $\Omega$ at level $n$, with edges given by restriction. Write $W_n$ for the automorphism group through level $n$. Give two distinct automorphisms agreeing through level $n$ but differing at level $n+1$ distance $\varepsilon_n=|W_n|^{-1}$. The Hausdorff formula below is a special case of the profinite subgroup formula \cite[Theorem~2.4]{ref12}. We include the proof to relate it to Proposition~7.1.

\noindent \textbf{Proposition~7.3.} For $d\ge2$ the tree $\mathcal T$ is a regular rooted $d$-ary tree. The inverse limit $\Gamma$ of the groups $\Gamma_n$ acts faithfully, and
\[
\dim_{\mathrm H}\Gamma=\lim_n\frac{\log|\Gamma_n|}{\log|W_n|}
=\frac{\eta(T)}{\log(d!)}.
\]

\noindent \textbf{Proof.} Separability gives exactly $d$ extensions per vertex. The images of the embeddings generate $L_n$, giving faithfulness at depth $n$. Compatible actions identify the inverse limit with a closed subgroup. Since $|W_n|=(d!)^{(d^n-1)/(d-1)}$, Proposition~7.1 gives the ratio limit, say $\delta$. There are exactly $|\Gamma_n|$ nonempty level cylinders, each of Haar probability $1/|\Gamma_n|$ and diameter at most $|W_n|^{-1}$. These covers give the Hausdorff upper bound. For $0<\lambda<\delta$ every sufficiently small set of positive diameter $|W_n|^{-1}$ lies in one such cylinder and has outer measure at most $|W_n|^{-\lambda}$. Singletons have measure zero in this case. Summing over a cover gives the lower bound.~$\square$

\noindent \textbf{Remark (box dimensions).} The level ratio agrees with the calculation \emph{along the level scales} in \cite[Propositions 7 and 12]{ref13}. For unrestricted radii the distinction matters. If $N(\varepsilon)$ is the minimum number of closed balls of radius $\varepsilon$ covering $\Gamma$, then $\varepsilon_0=1$ and for every $n\ge1$ we have
\[
N(\varepsilon)=|\Gamma_n|\qquad
(\varepsilon_n\le\varepsilon<\varepsilon_{n-1}).
\]

Indeed the balls in this interval specify exactly the restrictions through level $n$. The minimum of $\log N(\varepsilon)/\log(1/\varepsilon)$ on the interval occurs at its left endpoint. Its supremum uses the denominator $\log |W_{n-1}|$ for $n\ge2$. Since $\log |W_n|/\log |W_{n-1}|\to d$, we obtain
\[
\underline{\dim}_{\mathrm B}\,\Gamma=\delta,\qquad
\overline{\dim}_{\mathrm B}\,\Gamma=d\delta,\qquad
\delta=\eta(T)/\log(d!).
\]

Compare \cite[equations (1.4)–(1.5)]{ref14}. In particular a level limit alone does not imply equality of the two box dimensions for this metric.

\subsection{Intermediate growth rates}

\noindent \textbf{Example~7.4 (the basilica polynomial).} For $f(y)=y^2-1$, take $T(x)=\sqrt{1+x}$ and $x_0=1$. The orbit increases to the positive fixed point $\alpha=(1+\sqrt5)/2$, since $x<T(x)<\alpha$ for $1\le x<\alpha$. Here
\[
d=2,\qquad \eta(T)=\tfrac23\log 2.
\]

Indeed, $f^{\circ n}(X_n)=x$ and $K_n=\mathbb A(X_n)$. The polynomial $f^{\circ n}(y)-x$ is irreducible over $\mathbb A(x)$ by primitivity and linearity in $x$ in the two-variable polynomial ring. Thus $r=0$ works and $L_n$ is its splitting field. Over $\overline{\mathbb Q}(x)$ the critical point zero has exact period two under $f$. Pink \cite[Theorems 2.8.2 and 2.3.2]{ref15} identifies the geometric group up to tree conjugacy and gives dimension $1-1/(2^2-1)=2/3$ (see also \cite{ref16}). Extending constants from $\mathbb A$ to $\mathbb A(i)=\overline{\mathbb Q}$ changes each group order by a factor of at most two, which disappears in Proposition~7.3. This transfers the known dimension to an intermediate growth rate for a one-state square-root realization.

\noindent \textbf{Proposition~7.5 (a superattracting example).} For
\[
T(x)=1-\frac{\sqrt{1-4x+2x^2}}{1-2x},\qquad x_0=1/10,
\]
the origin is a fixed point of order two. We may take $r=0$, and
\[
d=2,\quad a_0=2,\quad a_n=2^{2^{n-1}}\ (n\ge1),\quad
\eta(T)=\tfrac12\log 2.
\]

\noindent \textbf{Proof.} Write $g(x)=2x^2/(1-2x)^2$ and $q(x)=1-4x+2x^2$. On $0<x\le1/10$ we have $0<T(x)=g(x)/(1+\sqrt{1-g(x)})\le(25/8)x^2<x$. Thus the one-state square-root system converges to zero, and $T(x)=x^2+4x^3+O(x^4)$.

\noindent \textbf{Shared square classes.} Work first over $\mathbb C(x)$. Use labeled paths starting at $x$, with successors $Y=1\pm\sqrt{1-g(X)}$ at a vertex $X$. Let $V_n$ be the set of $2^n$ labeled paths of length $n$, with $V_0=\{x\}$. In expressions indexed by $X\in V_n$, use $X$ also for the terminal value. Paths are counted with their labels even before independence is proved. Write $M_n$ for the field generated by all paths through depth $n$. It is Galois because embeddings permute the paths. All values are nonconstant by the correspondence $Y(2-Y)=g(X)$. Now
\[
1-g(Y)=\frac{q(Y)}{(1-2Y)^2},\qquad
q(Y)=1-2g(X)=\frac{1-4X}{(1-2X)^2}.
\]

The two children of $X$ therefore require the same square class to produce their own children. In particular
\[
M_1=\mathbb C(x)(\sqrt{q(x)}),\qquad
M_{n+2}=M_{n+1}\bigl(\sqrt{1-4X}:X\in V_n\bigr)\quad(n\ge0).
\]

\noindent \textbf{Specialization points.} Put $\Sigma_0=\{1/4\}$ and $\Upsilon_0=\{1/2\}$. For either sequence $\mathcal Z\in\{\Sigma,\Upsilon\}$ define
\[
\mathcal Z_{j+1}=\{b\in\overline{\mathbb Q}:g(b)=y(2-y)
\text{ for some }y\in \mathcal Z_j\}.
\]

Every member of $\mathcal Z_j$ has degree $2^j$ over $\mathbb Q$. To see this, write $w=b/(1-2b)$, so $w^2=y(2-y)/2$ and $b=w/(1+2w)$. Fix extensions of the usual normalized prime valuations to $\overline{\mathbb Q}$. The first steps for $\Sigma$ and $\Upsilon$ give $w^2=7/32$ and $3/8$, respectively. For $\Sigma$ use the prime 7 and for $\Upsilon$ the prime 3. Positive valuation of $w$ gives the same valuation for $b$, and positive valuation of $y$ halves at the next step because $2-y$ is a unit. Both choices of $w$ give finite points. Thus at level $j\ge1$ the valuation is $2^{-j}$. Its denominator divides the ramification index, so the degree is at least $2^j$ and is at most $2^j$ by the quadratic construction.

\noindent \textbf{One odd valuation.} Fix $b\in \Sigma_n$. No specialized path starting at $b$ can reach $1/2$ or $1/4$ at depth $j<n$. Otherwise $b\in \Upsilon_j\cup \Sigma_j$ would have degree $2^j$, contradicting its degree $2^n$. In particular every vertex through depth $n$ stays finite at any place above $b$: a first pole would require a parent equal to $1/2$. Also $q(b)\ne0$. Its zeros have degree two, and for $n=1$ the polynomial of $\Sigma_1$ is $4x^2+28x-7$, coprime to $q$. Consequently all the generators in the displayed tower through $M_{n+1}$ are square roots of local units. These steps are unramified at $b$ since the residue characteristic is zero.

At any fixed place of $M_{n+1}$ over $b$, exactly one labeled path reaches $1/4$ at depth $n$. For $n=0$ this is immediate. Otherwise a path exists by the backward construction, since both children specialize at each step. Until the last step the required child belongs to some $\Sigma_j$ with $j>0$ and has positive 7-adic valuation, whereas its sibling has valuation zero. At the last step the children are $1/4$ and $7/4$. This also proves uniqueness. Along that path
\[
\frac{dY}{dX}=\frac{g'(X)}{2(1-Y)},\qquad
g'(X)=\frac{4X}{(1-2X)^3}
\]
is finite and nonzero at each step. The intermediate values with positive 7-adic valuation are nonzero and different from $1$ and $1/2$, and the terminal value is $1/4$. Since $x-b$ is a local parameter, precisely one $1-4X$ at depth $n$ has valuation one, and all others have valuation zero.

\noindent \textbf{Induction on paths.} The action through depth one is transitive because $q$ has simple zeros. Suppose that $\operatorname{Gal}(M_{n+1}/\mathbb C(x))$ is transitive on paths of length $n+1$, hence also on their length-$n$ prefixes. Transporting the place just constructed isolates each prefix in turn. Parity of valuations proves independence of all $2^n$ square classes over $M_{n+1}$. Hence $[M_{n+2}:M_{n+1}]=2^{2^n}$. For each prefix $X$, changing the sign of its new square root exchanges the successors of each of its two children while fixing all paths through depth $n+1$. The restriction map onto the preceding Galois group is surjective, so the action at depth $n+2$ is transitive as well.

A single path now has degree $2^n$ at depth $n$ and its normal closure is $M_n$. Over $\mathbb A(x)$ the path degrees and normal-closure degrees are at least the geometric ones by extension of constants. They are bounded above by the same numbers by the quadratic path equations and the shared square classes, respectively. Equality gives the asserted kernels and Proposition~7.1 gives the rate.~$\square$

\section{A one-period criterion for real radicals}

Fix a side visited periodically and a block length $k$ preserving it. In the field of convergent real Puiseux germs on that side let $B/F$ be finite. Write $\operatorname{Rad}_{\mathbb R}(B)$ for the union of finite real radical towers there. Consider the conditions
\[
X_0,\ldots,X_{k-1}\in\operatorname{Rad}_{\mathbb R}(B),
\qquad \sigma^k(B)\subseteq\operatorname{Rad}_{\mathbb R}(B).
\]

\noindent \textbf{Proposition~8.1.} These conditions suffice for real radical realization.

\noindent \textbf{Proof.} Take finitely many field generators of $B$ over $\mathbb A$. Choose expressions for their block shifts and for the $k$ outputs. Each uses finitely many real radicals with eventual fixed signs by Lemma~4.4. Evaluate on a sufficiently late algebraic initial point. Hold the generator vector for $k-1$ ticks, then apply the block update. A cyclic permutation of $k$ indicator coordinates selects the observation and controls the update by polynomial combinations. Every block expression is evaluated only on the stored block-start vector.~$\square$

Write $\operatorname{Quad}_{\mathbb R}(B)$ for the corresponding union using only real square roots.

\noindent \textbf{Theorem~8.2 (square-root block criterion).} A real square-root realization exists if and only if the conditions of Proposition~8.1 hold with $\operatorname{Quad}_{\mathbb R}$ in place of $\operatorname{Rad}_{\mathbb R}$ for some finite $B/F$ and the period $k\in\{1,2\}$ of a recurrent side.

\noindent \textbf{Proof.} The construction in Proposition~8.1 preserves the square-root restriction. Conversely choose $N$ such that all $G_n$ for $n\ge N$ are 2-groups. Fix a recurrent side and identify fields with their images under Lemma~4.3. Put $\widehat L_n=L_n(i)$ and let $B_n$ be its real subfield. Complex conjugation preserves $\widehat L_n$ by normality over the real field $F$. Taking real and imaginary parts gives $\widehat L_n=B_n(i)$ and $[\widehat L_n:B_n]=2$.

Set $B=B_N$, finite over $F$. The extension $\widehat L_{N+k}/B$ is Galois since $\widehat L_{N+k}/F$ is Galois. Its degree is a power of two because $[\widehat L_N:B]=2$ and $[\widehat L_{j+1}:\widehat L_j]$ divides $a_j$ for $j\ge N$. In a finite 2-group every subgroup can be reached from the whole group by steps of index two (successively take maximal subgroups containing the target). Apply this to the subgroup fixing $B_{N+k}$. The fixed fields give a quadratic tower from $B$ to $B_{N+k}$ inside the real Puiseux field. Completing the square at each step yields
\[
B_{N+k}\subseteq\operatorname{Quad}_{\mathbb R}(B).
\]

After $k$ transitions the parameter returns to the same side. Lemma~4.3 iterated $k$ times sends $\widehat L_N$ into $\widehat L_{N+k}$ and preserves reality. Hence $\sigma^k(B)\subseteq B_{N+k}$. Finally $X_0,\ldots,X_{k-1}$ are real elements of $E_{N+k}$ and therefore lie in $B_{N+k}$.~$\square$

\subsection{What the tree action forgets}

\noindent \textbf{Proposition~8.3.} Two analytic orbits can have isomorphic towers of groups with compatible actions on their rooted embedding trees, although only one admits real radical realization.

\noindent \textbf{Proof.} Use the construction of Section~6.2 with $P_\pm(y)=y^3\pm3y$ and the inverse branch through zero in each case. For $P_+$ the critical points are $\pm i$ with values $\pm2i$, so Lemma~6.3 applies unchanged. For both signs, $t=P_\pm(X_0)$ and $L_n$ is generated over $K_0$ by the roots at levels $1,\ldots,n$ of $P_\pm(y)=t^{2^j}$. Indeed all roots at each of these levels are conjugate over $K_0$ by the degree calculation of Proposition~6.5. The action embeds $\Gamma_n$ into $S_3^n$ and each successive kernel has order six. Thus the image is the entire product. Label the three roots once at each level. All $3^n$ words occur as embeddings because $[E_n:F]=3^n$. Restriction deletes the last letter, and the product acts coordinatewise for either sign.

The minus sign excludes real radicals by Proposition~6.5. For the plus sign the unique real root at input $s=t$ is
\[
\sqrt[3]{s/2+\sqrt{s^2/4+1}}+
\sqrt[3]{s/2-\sqrt{s^2/4+1}},
\]
as the two terms have product $-1$. Thus conjugation on the recurrent side supplies information absent from the unmarked action. It fixes every letter in the minus example and transposes two letters at each level in the plus example.~$\square$

\subsection{Descent to the algebraic part}

We now prove that the conditions of Proposition~8.1 are also necessary. The two issues are to remove transcendental hidden coordinates from a real radical computation and to identify a finite field that works again after a block.

An intermediate field of a real radical tower need not itself be obtainable by a real radical tower over the original base. For the quartic in Proposition~6.5, take the ordering from small positive $t$. The formula there, evaluated at $s=t^2$ with $t=P(X_0)\in K_0$, puts $X_1$ in a real radical tower over $K_0$. Yet $K_0(X_1)/K_0$ has degree four and no proper intermediate field. Its point stabilizer $S_3$ is maximal in the normal-closure group $S_4$. If the extension itself were a real radical tower, refinement into prime radical steps as in Lemma~6.4 would force a proper intermediate field. In contrast, for a repeated radical extension of odd total degree over a subfield of the real numbers, every intermediate field is a repeated radical extension of the base \cite[Theorem B]{ref9}. The next lemma uses the special role of relative algebraic closure.

\noindent \textbf{Lemma~8.4 (descent of real radicals).} Let $F\subseteq U$ be ordered fields in a common real closed field $\mathcal R$. For $V\subseteq \mathcal R$ containing $F$, put $c(V)=\{v\in V:v\text{ is algebraic over }F\}$. If $U=U_0\subseteq\cdots\subseteq U_h$ is a finite tower of real prime radicals in $\mathcal R$, then the fields $c(U_j)$ form a tower of real prime radicals, allowing trivial steps.

\noindent \textbf{Proof.} Consider $V\subseteq W=V(\beta)$ with $\beta^p\in V$ and prime $p$. Put $C=c(V)$ and $D=c(W)$. Here $C\subseteq D\subseteq\overline C$, where $\overline C$ denotes the algebraic closure of $C$ in $\mathcal R(i)$. The field $C$ is relatively algebraically closed in $V$. Thus $V$ and $\overline C$ are linearly disjoint over $C$. Indeed each irreducible polynomial over $C$ remains irreducible over $V$, since the coefficients of any monic factor are algebraic over $C$ and lie in $V$. Apply the primitive element theorem to each finite subextension.

If $D\ne C$, then $[D:C]=[VD:V]=p$ and $W=VD$, since a nontrivial real prime radical has degree $p$ by the norm argument in Lemma~6.4. Write
\[
\beta=\sum_{\nu=1}^b v_\nu d_\nu,\qquad v_\nu\in V,\quad d_\nu\in D,
\]
with the $v_\nu$ linearly independent over $C$. This is possible since the $V$-span of $D$ is the field $VD$. Each $C$-embedding $\tau:D\to\overline C$ extends by the identity on $V$. It carries $\beta$ to $\zeta_\tau\beta$ for some $p$th root of unity. Independence over $\overline C$ yields $\tau(d_\nu)=\zeta_\tau d_\nu$ for every $\nu$. Consequently $d_\nu^p\in C$ for each $\nu$. Some $d_\nu$ lies outside $C$, and it generates $D/C$ by primality. The inherited order gives a real radical step, with a possible sign change for $p=2$.~$\square$

\subsection{Recurrence of a finite ordered extension}

We use the following uniqueness fact twice. For an ordered algebraic extension $B/F$, an order-preserving embedding of $F$ into a real closed field extends to at most one order-preserving embedding of $B$ there. Each element of $B$ is specified by its rank among the distinct real roots of its minimal polynomial over $F$. This rank is preserved because an ordered embedding extends to a real closure, where all the real roots occur in order.

\noindent \textbf{Theorem~8.5 (one-period criterion).} Under the hypotheses of Section~3, a real radical realization exists if and only if on some recurrent side of period $\kappa\in\{1,2\}$ there is a finite extension $B/F$ in the convergent real Puiseux field satisfying
\[
X_0,\ldots,X_{\kappa-1}\in\operatorname{Rad}_{\mathbb R}(B),
\qquad \sigma^\kappa(B)\subseteq\operatorname{Rad}_{\mathbb R}(B).
\]

For any stabilized index $r\ge1$ the first condition is automatic, since $X_0,X_1\in F$. Thus only the inclusion for the one-period shift needs to be checked.

\noindent \textbf{Proof.} Sufficiency is Proposition~8.1. Suppose a realization exists. Reindex its tail so that the state $s_j$ gives output $x_j$. Form the tuples
\[
Y_j=(s_j,x_j,\ldots,x_{j+r}).
\]

\noindent \textbf{Step 1. A sequence of generic past states.} Take the Zariski closure over $\mathbb A$ of a sufficiently late tail of the tuples. All tuples are $\mathbb A$-rational. We take closures and irreducible components over $\mathbb A$ throughout. These closures stabilize by Noetherianity. Let $\delta_0$ be the maximum dimension of the irreducible components of this stabilized closure and choose a component $Z^\ast$ of dimension $\delta_0$. For every sufficiently late tail, $Z^\ast$ lies in the union of the closure of the tail points on $Z^\ast$ and the other components. Irreducibility and maximality as a component imply that the points of this tail on $Z^\ast$ are dense there. Enumerate the proper closed subsets of $Z^\ast$ defined over the countable field $\mathbb A$. Choose increasing times $j_l$ such that $Y_{j_l}$ lies on $Z^\ast$ and avoids the first $l$ subsets. This is possible because their finite union cannot cover $Z^\ast$.

Use the diagonal procedure of Lemma~2.1 along these times, including every fixed integer offset, the corresponding intermediate computations and the signs of $x_{j_l+\mu}-\alpha$ for integer $\mu$. Negative offsets are defined for all large $l$. The additional signs fix a recurrent side at each offset. They are selected separately because $\alpha$ may be transcendental over $\mathbb A$. Denote the resulting tuples by $Y^{(\mu)}$ and work in a real closure $\mathcal R$ of the resulting ordered field. For each $\mu\le0$ put $U_\mu=\mathbb A(Y^{(\mu)})$. Then
\[
\delta_0=\operatorname{trdeg}_{\mathbb A} U_0
\le\operatorname{trdeg}_{\mathbb A} U_\mu\le\delta_0.
\]

The first inequality holds because the state and every output in the later tuple are obtained by finitely many real radical computations from the earlier state. The last follows from the stabilized closure. Hence the polynomial relations of each $Y^{(\mu)}$ define a whole component of dimension $\delta_0$, since a proper closed subset of an irreducible component has smaller dimension.

\noindent \textbf{Step 2. Finite choices.} At offset $\mu$ the observation window identifies $F$ with a subfield $F_\mu$ of $U_\mu$, by the analytic identity theorem. Its order is the order of germs on the selected side. Put $A_\mu$ equal to the relative algebraic closure of $F_\mu$ in $U_\mu$. For a transcendence basis $\mathbf t$ of $U_\mu/F_\mu$, independence persists over $A_\mu$ by algebraicity. Thus $[A_\mu:F_\mu]=[A_\mu(\mathbf t):F_\mu(\mathbf t)]\le[U_\mu:F_\mu(\mathbf t)]<\infty$ by finite generation. The component determines $U_\mu$ as a function field with distinguished coordinate functions, hence determines the pair $F_\mu\subset A_\mu$ up to the coordinate identification. For a fixed side a finite extension of the ordered field $F$ has only finitely many compatible orders, since each is induced by an embedding into a real closure of $F$.

There are therefore offsets $\mu<\nu\le0$ with the same component, side and induced order on the algebraic part under the coordinate identification. That is, the order pulled back from $A_\nu$ agrees with the given order on $A_\mu$. Agreement on the observation field already follows from the common side. Write $k=\nu-\mu$. The coordinate isomorphism restricts to an order-preserving isomorphism $\theta:A_\mu\to A_\nu$ carrying each observation coordinate to the corresponding later one. No compatibility of the orders on the full hidden state fields is required.

\noindent \textbf{Step 3. Descent and substitution.} Starting with $U_\mu$, compute the $k$ outputs and the later tuple $Y^{(\nu)}$ in a finite tower of real radicals, refined into prime steps. The final field contains $A_\nu$. Every later output is algebraic over $F_\mu$ by Section~3, and $F_\nu$ is generated by such outputs. Thus $A_\nu$ and the block outputs lie in the algebraic part over $F_\mu$ of the final field. Lemma~8.4 with base $F_\mu$ and starting field $U_\mu$ puts all of them in a real radical tower over $A_\mu$.

The elements of $\mathcal R$ algebraic over $F_\mu$ form a real closure of $F_\mu$. Identify this closure over $F_\mu$ with the elements algebraic over $F$ in the convergent real Puiseux field on the selected side. The convergent real Puiseux field is real closed because adjoining $i$ gives the algebraically closed complex Puiseux field by Newton–Puiseux. Its subfield algebraic over $F$ is therefore a real closure of $F$. The identification respects all future observations, since their signs under every polynomial test agree with the germ order by the argument of Lemma~2.1. Apply the uniqueness of ordered algebraic embeddings above to the observation field over $F_\mu$.

Let $B$ be the image of $A_\mu$. Under this identification $\theta$ and substitution by $T^{\circ k}$ agree on $F$, sending $X_j$ to $X_{j+k}$ for $0\le j\le r$. Both maps on $B$ preserve order, since the block returns to the same side. By the same uniqueness applied over the common image of $F$ they agree on $B$. Hence the image of $A_\nu$ is exactly $\sigma^k(B)$. Together with the descended block outputs this proves both conditions of Proposition~8.1 for length $k$.

\noindent \textbf{Step 4. Reduction to one period.} Let $\kappa$ be the period of the chosen side. Then $k=\ell\kappa$ for a positive integer $\ell$. In the same real Puiseux field form the compositum
\[
B'=\prod_{j=0}^{\ell-1}\sigma^{j\kappa}(B).
\]

Each factor is finite over $\sigma^{j\kappa}(F)\subseteq E_{j\kappa}$, and $E_{j\kappa}/F$ is finite. Thus adjoining each factor to $F$ gives a finite extension, so $B'/F$ is finite. The one-period shift takes every factor except the last into $B'$, and the last into $\sigma^k(B)\subseteq\operatorname{Rad}_{\mathbb R}(B)$. Every real radical tower over $B$ can be composed with $B'$ inside the same ordered field, retaining the chosen roots. Hence
\[
\sigma^\kappa(B')\subseteq B'\operatorname{Rad}_{\mathbb R}(B)
\subseteq\operatorname{Rad}_{\mathbb R}(B').
\]

Since $\kappa\le k$, Step 3 puts the first $\kappa$ outputs in $\operatorname{Rad}_{\mathbb R}(B)\subseteq\operatorname{Rad}_{\mathbb R}(B')$. This proves necessity with $B'$ as witness.~$\square$

Theorem~8.5 gives the same period bound as Theorem~8.2. The proof gives no bound for the degree of the witnessing extension in terms of $T$ alone. Theorem~8.2 also supplies a construction from the normal closures in the square-root case.

\subsection{Questions}

For fixed $d\ge2$, which values of $\eta(T)/\log(d!)$ occur? How does the set change for superattracting germs of order two? For $d=2$, the examples in Section~7 give the values $0,1/2,1$ already at order two. By monotonicity in Proposition~7.1, a single strict inequality $a_n<2^{2^n}$ excludes the upper endpoint. Further questions concern the minimum initial algebraic information needed to absorb the bounded indices of Theorem~3.2 and the tradeoff between radical depth and state dimension.

\section*{AI disclosure}

ChatGPT (GPT-6.3 Astra) was used for the initial research, proof development and verification, literature checks, drafting and revision. Work in Codex included preparing and checking the \LaTeX{} source and PDF. ChatGPT developed the descent and recurrence arguments in Lemma~8.4 and Theorem~8.5 and checked and incorporated the proposals described below.

Claude Opus 5.6 and Gemini 3.1 Pro provided AI reviews. Claude Opus 5.6 proposed the base-independence argument, the square-root converse, the quartic formula and its use in Section~8.2, the tree-dimension interpretation, the box dimension calculation, the basilica and superattracting examples, the paired cubic examples and the use of ordered real closures. Claude Opus 5.6 subsequently reviewed the descent and recurrence arguments and proposed the reduction to one period.

\end{document}